\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\lean}[1]{\texttt{#1}}

\title[Counterexamples to the Dixmier conjecture for $A_2$ of large index]{Counterexamples to the Dixmier conjecture for the second Weyl algebra\\ of arbitrarily large index}
\author{Akihiro Maeda}
\email{5124053z@g.hit-u.ac.jp}
\date{Version 2, December 2026}

\begin{document}

\begin{abstract}
Let $g$ be a polynomial of degree $d\ge1$ over a field of characteristic zero. We give explicit
ordinary differential operators $P$, $Q$ with Laurent polynomial coefficients, of orders $2d$ and
$d(2d-1)$, such that $[P,Q]=1$; here $P=W^2+\partial_z+\frac1{2z}$ with $W=z^{-1}g(\partial_z)$, and
$Q$ is given by a closed formula. From these pairs we construct, for every $d\ge2$, an injective,
non-surjective endomorphism of the second Weyl algebra over $\mathbb Q$ under which the generators
are sent to differential operators of orders $0$, $2d$, $d(2d-1)$ and $d(2d+1)$. These are
counterexamples to the Dixmier conjecture for the second Weyl algebra, and the index of the image
is at least $2d$. The first counterexample, due to Kiselev, is an instance of the construction with $d=2$ and has index $4$. The identity $[P,Q]=1$ is formalized in Lean~4. The theorem on the
second Weyl algebra is not formalized; it has a written proof and was verified by exact computation
for $d=2$, $3$ and $4$.
\end{abstract}

\maketitle

\section{Introduction}

Let $K$ be a field of characteristic zero. The equation
\[
  [P,Q]=PQ-QP=1
\]
for ordinary differential operators $P$, $Q$ is known as the \emph{string equation}. When the
coefficients are polynomials it is the subject of the Dixmier conjecture for the first Weyl algebra
\cite{Dixmier}. For coefficients that are formal power series, and coprime orders, the solutions
were described by Schwarz \cite{Schwarz}. The case of non-coprime orders is less explored: the
preprint of Zheglov \cite{Zheglov} treats formal power series coefficients for general orders, and
Kiselev \cite{Kiselev} constructs formal pairs of orders $(6,9)$ and $(16,12)$.

In this paper the coefficients are Laurent polynomials, that is, we work in the ring
$K[z,z^{-1}][\partial_z]$ of differential operators on the torus $\mathbb{G}_m$. We attach to every
polynomial $g$ an explicit solution of the string equation with non-coprime orders.

\begin{theorem}\label{thm:z}
Let $g\in K[s]$ have degree $d\ge1$ and leading coefficient $a_d$. In $K[z,z^{-1}][\partial_z]$ put
\[
  W=z^{-1}g(\partial_z),\qquad P=W^2+\partial_z+\frac1{2z},\qquad
  Q=z+\sum_{j=0}^{d-1}h_j(\partial_z)\,W\,P^j ,
\]
where the polynomials $h_j\in K[s]$ are defined by
\begin{equation}\label{eq:h}
  h(s,\lambda)=\sum_{j=0}^{d-1}h_j(s)\lambda^j=2\int_0^1g'\bigl(\lambda+t^2(s-\lambda)\bigr)\,dt
  =\sum_{k=0}^{d-1}\frac{2(k+1)}{2k+1}\,\frac{g^{(k+1)}(\lambda)}{(k+1)!}\,(s-\lambda)^k .
\end{equation}
Then $[P,Q]=1$. The orders of $P$ and $Q$ are $2d$ and $d(2d-1)$, and their leading coefficients
$a_d^2z^{-2}$ and $4^d\binom{2d}{d}^{-1}a_d^{2d}z^{1-2d}$ are units of $K[z,z^{-1}]$.
\end{theorem}

The orders are $(2,1)$, $(4,6)$, $(6,15)$, $(8,28)$, \dots; for $d\ge2$ the number
$d(2d-1)/(2d)$ is not an integer, so neither order divides the other.

\medskip\noindent\textbf{Examples.}
For $g=s$: $Q=z+2W$. For $g=s^2+a$: $h=\frac43s+\frac83\lambda$ and
\[
  P=\bigl(z^{-1}(\partial_z^2+a)\bigr)^2+\partial_z+\frac1{2z},\qquad
  Q=z+\tfrac43\,\partial_z\,W+\tfrac83\,W\,P .
\]

\begin{theorem}\label{thm:intro2}
For every $d\ge2$ there is an injective, non-surjective endomorphism of the second Weyl algebra
$A_2(\Q)=\Q\langle x_1,x_2,\partial_1,\partial_2\rangle$ under which $x_1$, $\partial_2$, $x_2$,
$\partial_1$ are sent to differential operators of orders
\[
  0,\qquad 2d,\qquad d(2d-1),\qquad d(2d+1).
\]
\end{theorem}

This is Theorem~\ref{thm:family}. By Proposition~\ref{prop:index} the image has index at least
$2d$, so for $d\ge3$ these endomorphisms cannot be obtained from the endomorphisms of Kiselev,
which have index $4$, by composing with automorphisms of $A_2$. The images of $\partial_2$ and $x_2$ are $P/f^2$ and $Q/f$, where
$f$ is the image of $x_1$ and $(P,Q)$ is the pair of Theorem~\ref{thm:z} for
$g=s+(-1)^d(2d-1)s^d$, in the form with $\hbar$ of Section~\ref{sec:spectral}, with $z$,
$\partial_z$ and $\hbar$ replaced by suitable elements of $A_2$. Such an
endomorphism is a counterexample to the Dixmier conjecture for $A_2$.

The Dixmier conjecture for the $n$-th Weyl algebra implies the Jacobian conjecture in dimension
$n$, and is implied by the Jacobian conjecture in dimension $2n$ \cite{Tsuchimoto,BKK}. In July
2026 Alp\"oge gave a counterexample to the Jacobian conjecture in dimension three, and
counterexamples are now known in every dimension greater than two (see \cite{Gao}); hence the
Dixmier conjecture fails for the $n$-th Weyl algebra for every $n\ge3$, and the cases $n=1,2$
remained. For $n=2$ the first counterexample is
due to Kiselev \cite{KiselevA2} (see also Petkov \cite{Petkov}); it is an instance of
Theorem~\ref{thm:weyl2} with $d=2$, for $g=s(s+1)/\sqrt3$, and has orders $(0,4,6,10)$
(Remark~\ref{rem:kiselev}). The general statement,
Theorem~\ref{thm:weyl2}, applies to every $g$ with a simple root, under conditions that are solved
by linear equations. We did not find the cases $d\ge3$, or the pairs of Theorem~\ref{thm:z}, in the
literature; we make no claim of a complete survey. The existence and non-surjectivity of
Kiselev's endomorphism are formalized in Lean \cite{KiselevA2}; for $d\ge3$ no such formalization
exists (see below).

Since the coefficients in Theorem~\ref{thm:z} are Laurent polynomials, it has no direct bearing on
the Dixmier conjecture for the first Weyl algebra. Its Poisson analogue is elementary, and a
Laurent polynomial Jacobian pair of degrees $(4,6)$ appears in \cite[Remark~2.7]{GGV}; it is the
classical limit of our pair for $g=3s^2-\frac1{12}$ (Section~\ref{sec:classical}).

\subsection*{Status of the proofs}
Theorem~\ref{thm:main}, the identity $[P,Q]=1$ in an abstract algebra, is formalized in Lean~4 with
Mathlib \cite{mathlib} (Section~\ref{sec:lean}). Theorem~\ref{thm:weyl2}, on which
Theorem~\ref{thm:intro2} rests, has a written proof only; the endomorphisms were verified by exact
computation for $d=2$, $3$ and $4$ (Section~\ref{sec:weyl2ex}).

\subsection*{Method}
Let $A$ be the operator algebra. In the ring $\End_K(A)$ the left multiplications $L_a$ commute
with the right multiplication $\lambda=R_P$ by $P$. The element $U=L_{\partial}-\lambda$ commutes with
$\lambda$ and satisfies $[U,L_z]=1$, so polynomials in $(\lambda,U)$ act on $A$, and
$Q-z=h(L_\partial,\lambda)\cdot W$. The identity $[P,Q]=1$ then follows from one identity in
$\End_K(A)$, Proposition~\ref{prop:core}, evaluated at $1\in A$.

\section{Statement in an abstract algebra}\label{sec:setting}

Let $A$ be a $K$-algebra with elements $D$, $z$, $c$ such that
\begin{equation}\label{eq:rel}
  zc=cz=1,\qquad Dz=zD+1 .
\end{equation}
The model is $A=K[z,z^{-1}][\partial_z]$ with $D=\partial_z$, $c=z^{-1}$. For a polynomial $p$ write
$p^{[m]}=p^{(m)}/m!$ for its Hasse derivatives, so that
$p(\lambda+u)=\sum_mp^{[m]}(\lambda)u^m$.

\begin{theorem}\label{thm:main}
Let $g\in K[s]$ and put
\[
  W=c\,g(D),\qquad P=W^2+D+\tfrac12c,\qquad \ad(x)=Dx-xP\quad(x\in A),
\]
\begin{equation}\label{eq:Q}
  Q=z+\sum_{k=0}^{\deg g-1}\frac{2(k+1)}{2k+1}\;\ad^k(W)\;g^{[k+1]}(P).
\end{equation}
Then $PQ-QP=1$.
\end{theorem}

The two descriptions of $Q$ agree: by \eqref{eq:h}, $h(s,\lambda)=\sum_kb_k\,g^{[k+1]}(\lambda)(s-\lambda)^k$
with $b_k=\frac{2(k+1)}{2k+1}$, and if every monomial $s^i\lambda^j$ is read as $x\mapsto D^ixP^j$
then $(s-\lambda)^k$ becomes $\ad^k$ and $h$ becomes $x\mapsto\sum_jh_j(D)\,x\,P^j$.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

\subsection{Polynomials in $(\lambda,U)$}
Let $B=\End_K(A)$, let $L_a\in B$ be left multiplication by $a\in A$ and let $\lambda=R_P\in B$ be
right multiplication by $P$. Then $a\mapsto L_a$ is a homomorphism of $K$-algebras, and $\lambda$
commutes with every $L_a$. Put
\[
  U=L_D-\lambda,\qquad\text{so that}\qquad U(x)=Dx-xP=\ad(x).
\]
The elements $\lambda$ and $U$ commute, hence there is a ring homomorphism
\[
  \phi:K[\lambda][u]\longrightarrow B,\qquad \lambda\mapsto\lambda,\quad u\mapsto U .
\]
Its image is commutative. From \eqref{eq:rel}, $UL_z=L_zU+1$ and $\lambda L_z=L_z\lambda$, and
therefore, by induction on the degree in $u$,
\begin{equation}\label{eq:der}
  \phi(p)\,L_z=L_z\,\phi(p)+\phi(\partial_up)\qquad(p\in K[\lambda][u]).
\end{equation}

\subsection{The polynomials $G$ and $H$}
Define $G,H\in K[\lambda][u]$ by
\[
  G(u)=g(\lambda+u)=\sum_{m\ge0}g^{[m]}(\lambda)\,u^m,\qquad
  H(u)=\sum_{k\ge0}\frac{2(k+1)}{2k+1}\,g^{[k+1]}(\lambda)\,u^k .
\]
Comparing coefficients of $u^k$ gives $(2k+1)H_k=2(k+1)G_{k+1}$, that is,
\begin{equation}\label{eq:A}
  H=2\,\partial_uG-2u\,\partial_uH,\qquad\text{and by differentiation}\qquad
  2u\,\partial_u^2H=2\,\partial_u^2G-3\,\partial_uH .
\end{equation}
Since $U+\lambda=L_D$, Taylor's formula gives $\phi(G)=g(L_D)=L_{g(D)}$ and likewise
$\phi(\partial_uG)=L_{g'(D)}$.

\subsection{The core identity}
Write $z$, $c$ for $L_z$, $L_c$ and
\[
  g_0=\phi(G),\quad g_1=\phi(\partial_uG),\quad g_2=\phi(\partial_u^2G),\qquad
  h_0=\phi(H),\quad h_1=\phi(\partial_uH),\quad h_2=\phi(\partial_u^2H).
\]
These six elements and $U$ commute with each other. By \eqref{eq:der} and \eqref{eq:A},
\begin{gather}
  g_0z=zg_0+g_1,\quad g_1z=zg_1+g_2,\quad h_0z=zh_0+h_1,\quad h_1z=zh_1+h_2,\quad Uz=zU+1,
  \label{eq:z}\\
  h_0=2g_1-2Uh_1,\qquad 2Uh_2=2g_2-3h_1 .\label{eq:AB}
\end{gather}
Multiplying the relations \eqref{eq:z} by $c$ on both sides gives
\begin{equation}\label{eq:c}
  c\,a=a\,c+c\,a'c\quad\text{for }(a,a')\in\{(g_0,g_1),(g_1,g_2),(h_0,h_1),(h_1,h_2)\},\qquad cU=Uc+c^2 .
\end{equation}

\begin{proposition}\label{prop:core}
Let $\mathcal W=cg_0$, $\mathcal W_1=cg_1$ and $T=2U+c+2\mathcal W^2$. Then
\[
  T\,(h_0\mathcal W)+2(\mathcal W\mathcal W_1+\mathcal W_1\mathcal W)=Y\,T,\qquad
  Y=h_0\mathcal W+\mathcal Wc\,h_1+c\,h_1\mathcal W .
\]
\end{proposition}

\begin{proof}
All computations use only \eqref{eq:AB}, \eqref{eq:c} and the commutativity of
$g_0,g_1,g_2,h_0,h_1,h_2,U$ among themselves.

\emph{Step 1.} By \eqref{eq:c}, $[\mathcal W,h_0]=[c,h_0]g_0=c\,h_1\mathcal W$, hence
$[\mathcal W^2,h_0]\mathcal W=(\mathcal Wc\,h_1+c\,h_1\mathcal W)\mathcal W^2$ and
\[
  T(h_0\mathcal W)-YT=[\,2U+c,\;h_0\mathcal W\,]-(\mathcal Wc\,h_1+c\,h_1\mathcal W)(2U+c).
\]

\emph{Step 2.} Again by \eqref{eq:c}: $[U,h_0]=0$, $[c,h_0]=c\,h_1c$, $[U,\mathcal W]=-c\,\mathcal W$
and $[c,\mathcal W]=c\,\mathcal W_1c$. So $[2U+c,h_0\mathcal W]=c\,h_1c\,\mathcal W-2h_0c\,\mathcal W+h_0c\,\mathcal W_1c$,
and the proposition is equivalent to $E=0$, where
\[
  E=c\,h_1c\,\mathcal W-2h_0c\,\mathcal W+h_0c\,\mathcal W_1c
    -(\mathcal Wc\,h_1+c\,h_1\mathcal W)(2U+c)+2\mathcal W\mathcal W_1+2\mathcal W_1\mathcal W .
\]

\emph{Step 3.} Using $h_0c=c\,h_0-c\,h_1c$ we get $E=c\,S$ with
\[
  S=3h_1c^2g_0-2h_0cg_0+h_0cg_1c-h_1c^2g_1c-(g_0ch_1+h_1cg_0)(2U+c)+2g_0cg_1+2g_1cg_0 .
\]

\emph{Step 4.} Substitute $h_0=2g_1-2Uh_1$ and move $U$ to the left with
$h_1cg_0U=Uh_1cg_0+h_1c^2g_0$ and $g_0ch_1U=Ug_0ch_1+g_0c^2h_1$:
\begin{align*}
  S={}&h_1c^2g_0+2U(h_1cg_0-g_0ch_1)-2g_0c^2h_1-g_0ch_1c-h_1cg_0c\\
   &+2(g_0cg_1-g_1cg_0)+2g_1cg_1c-2Uh_1cg_1c-h_1c^2g_1c .
\end{align*}
By \eqref{eq:c}, $g_0cg_1-g_1cg_0=(g_0cg_2-g_1cg_1)c$ and
$h_1cg_0-g_0ch_1=(h_1cg_1-g_0ch_2)c$, which gives
\[
  S=h_1c^2g_0-2Ug_0ch_2c-2g_0c^2h_1-g_0ch_1c-h_1cg_0c+2g_0cg_2c-h_1c^2g_1c .
\]
Next $2Ug_0ch_2c=g_0c\,(2Uh_2)\,c-2g_0c^2h_2c=g_0c(2g_2-3h_1)c-2g_0c^2h_2c$, so
\[
  S=h_1\bigl(c^2g_0-cg_0c-c^2g_1c\bigr)+2g_0\bigl(ch_1c+c^2h_2c-c^2h_1\bigr).
\]
Both brackets vanish by \eqref{eq:c}, applied to $(g_0,g_1)$ and to $(h_1,h_2)$.
\end{proof}

\subsection{Evaluation at $1$}
Since $\phi(G)=L_{g(D)}$ we have $\mathcal W=L_W$, and $2P=2W^2+2D+c$ gives
\[
  T(x)=2(Dx-xP)+cx+2W^2x=2(Px-xP)\qquad(x\in A).
\]
In particular $T(1)=0$. Let $R=(h_0\mathcal W)(1)=h_0(W)$. Since
$h_0=\sum_kb_k\,g^{[k+1]}(\lambda)\,U^k$, $U^k(W)=\ad^k(W)$ and $p(\lambda)(x)=x\,p(P)$, we get
$R=Q-z$ with $Q$ as in \eqref{eq:Q}. Put $w=(\mathcal W\mathcal W_1+\mathcal W_1\mathcal W)(1)\in A$.
Applying Proposition~\ref{prop:core} to $1\in A$ gives
\[
  2(PR-RP)+2w=Y(T(1))=0 .
\]
On the other hand \eqref{eq:z} gives $\mathcal Wz=z\mathcal W+\mathcal W_1$, hence
$Tz=zT+2+2(\mathcal W\mathcal W_1+\mathcal W_1\mathcal W)$ in $B$, and evaluating at $1$,
\[
  2(Pz-zP)=2+2w .
\]
Adding the two equations, $2\,[P,z+R]=2$, that is, $[P,Q]=1$. \qed

\section{Orders and uniqueness}\label{sec:monomial}

\subsection{Orders}\label{sec:orders}
Let $A=K[z,z^{-1}][\partial_z]$ and let $\deg g=d\ge1$ with leading coefficient $a_d$. Denote by
$\sigma(X)$ the principal symbol of $X$, an element of $K[z,z^{-1}][\zeta]$ homogeneous in $\zeta$;
symbols are multiplicative. Then $\sigma(W)=\omega:=a_dz^{-1}\zeta^d$ and $\sigma(P)=\omega^2$
(order $2d$). If $x$ has order $m$ then $\ad(x)=\partial_zx-xP$ has order $m+2d$ and symbol
$-\sigma(x)\omega^2$. Hence $\ad^k(W)\,g^{[k+1]}(P)$ has order $d+2dk+2d(d-k-1)=d(2d-1)$ for every
$k$, with symbol $(-1)^k\binom{d}{k+1}a_d\,\omega^{2d-1}$. The sum of these symbols with the weights
of \eqref{eq:Q} is $a_d\,\omega^{2d-1}$ times
\[
  \sum_{k=0}^{d-1}\frac{2(k+1)}{2k+1}(-1)^k\binom{d}{k+1}
  =2d\int_0^1(1-t^2)^{d-1}\,dt=\frac{(2d)!!}{(2d-1)!!}=\frac{4^d}{\binom{2d}{d}}\ne0 .
\]
So $Q$ has order $d(2d-1)$ and leading coefficient $4^d\binom{2d}{d}^{-1}a_d^{2d}z^{1-2d}$. Together
with Theorem~\ref{thm:main} this proves Theorem~\ref{thm:z}.

\subsection{Uniqueness}\label{sec:unique}
Let $K'\supseteq K$ be a finite extension containing a $d$-th root of $a_d$, let
$F=K'[z^{1/d},z^{-1/d}]$, and let $E=F((\partial_z^{-1}))$ be the ring of formal pseudo-differential
operators with coefficients in $F$. The constants of $F$ are $K'$, and the leading coefficient
$a_d^2z^{-2}$ of $P$ is the $2d$-th power of the unit $\rho=a_d^{1/d}z^{-1/d}$ of $F$. Hence there is
a unique $R\in E$ of order one with leading coefficient $\rho$ and $R^{2d}=P$, and the usual argument
shows the following: if $X\in E$ has order $m$, then
\begin{equation}\label{eq:schur}
  \operatorname{ord}[P,X]<m+2d-1\ \Longrightarrow\
  \text{the leading coefficient of }X\text{ is }c\rho^m\text{ with }c\in K'.
\end{equation}
(The coefficient $f$ of $X$ at order $m$ satisfies $2d\,f'/f=m\,(z^{-2})'/z^{-2}$, so $f\rho^{-m}$
is a constant.) In particular the centralizer of $P$ in $E$ is $K'((R^{-1}))$, which is commutative.

\begin{proposition}\label{prop:unique}
Let $g$ have degree $d\ge1$. The centralizer of $P$ in $K[z,z^{-1}][\partial_z]$ is $K[P]$.
Consequently the differential operators $Q'$ with Laurent polynomial coefficients and $[P,Q']=1$
are exactly the operators $Q+f(P)$ with $f\in K[s]$.
\end{proposition}
\begin{proof}
Let $X\ne0$ be a differential operator commuting with $P$, of order $m$; write
$X=\sum_{i\le m}c_iR^i$ with $c_i\in K'$, $c_m\neq0$. The map $\delta=[Q,\,\cdot\,]$ is a derivation
of $E$ which preserves the centralizer of $P$ (Jacobi identity and $[P,Q]=1$). Since that
centralizer is commutative, $2dR^{2d-1}\delta(R)=\delta(P)=-1$, so
$\delta(R^i)=-\frac{i}{2d}R^{i-2d}$ and
$\delta^j(X)=\sum_i c_i\prod_{l<j}\bigl(-\tfrac{i-2dl}{2d}\bigr)R^{i-2dj}$. If $2d\nmid m$ then for
large $j$ this is a nonzero differential operator of negative order, which is absurd. So $m=2dn$,
and comparing leading coefficients $c_m\in K$; now $X-c_mP^n$ commutes with $P$ and has smaller
order, and we conclude by induction.
\end{proof}

\section{The classical analogue}\label{sec:classical}

On $K[\xi,z,z^{-1}]$ with the bracket $\{a,b\}=a_\xi b_z-a_zb_\xi$, let $g\in K[\xi]$,
$w=g(\xi)/z$ and $p=\xi+w^2$. Then $d\xi\wedge dz=-g(\xi)\,w^{-2}\,dp\wedge dw$, so
\[
  q=-\int g(p-w^2)\,w^{-2}\,dw=z+2\int_0^wg'(p-x^2)\,dx
\]
satisfies $\{p,q\}=1$, and $q\in K[\xi,z,z^{-1}]$. If $\deg g=d$, the degrees of $p$ and $q$ in
$\xi$ are $2d$ and $d(2d-1)$. Substituting $x=tw$ and $w^2=p-\xi$,
\[
  q=z+w\cdot2\int_0^1g'\bigl(p+t^2(\xi-p)\bigr)\,dt=z+h(\xi,p)\,w .
\]
Thus Theorem~\ref{thm:z} says that the classical formula $q=z+h(\xi,p)\,w$ remains valid for
operators, with $\xi=\partial_z$, provided $w$ is replaced by $W=z^{-1}g(\partial_z)$, $p$ by
$P=W^2+\partial_z+\frac1{2z}$, and each monomial $\xi^i\,w\,p^j$ is ordered as $\partial_z^i\,W\,P^j$.
The term $\frac1{2z}$ is the only quantum correction.

The pair of \cite[Remark~2.7]{GGV} is the case $g=3\xi^2-\frac1{12}$: with $\xi=x^2y+\frac16$ and
$z=x^{-1}$ their $Q$ is $p-\frac16$ and their $P$ is $q$.

\section{The form with \texorpdfstring{$\hbar$}{hbar} and a symmetry}\label{sec:spectral}

Let $A_\hbar$ be the algebra over $K[\hbar]$ generated by $z^{\pm1}$ and $\partial$ with
$[\partial,z]=\hbar$. In $A_\hbar$ put $W=z^{-1}g(\partial)$, $P=W^2+\partial+\frac{\hbar}{2z}$ and
$Q=z+\sum_jh_j(\partial)\,W\,P^j$. Applying Theorem~\ref{thm:main} in $A_\hbar[\hbar^{-1}]$ with
$D=\partial$ and with $z/\hbar$, $g/\hbar$ in place of $z$, $g$ gives $[P,Q]=\hbar$. Let $\alpha$ be
the automorphism of $A_\hbar$ with $\alpha(z)=z$, $\alpha(\partial)=\partial-\frac{\hbar}{2z}$
(conjugation by $z^{1/2}$), and $\tau$ the anti-automorphism with $\tau(z)=z$,
$\tau(\partial)=\partial$, $\tau(\hbar)=-\hbar$. Then
\[
  \widetilde P:=\alpha(P)=\widetilde W^{\,2}+\partial,\qquad
  \widetilde W:=\alpha(W)=z^{-1/2}g(\partial)\,z^{-1/2},
\]
and both are fixed by $\tau$. Put $\widetilde Q=\alpha(Q)$.

\begin{lemma}\label{prop:even}
$\tau(\widetilde Q)=\widetilde Q$.
\end{lemma}
\begin{proof}
It is enough to treat
$g=\sum a_ks^k$ with $a_0,\dots,a_{d-1}$ indeterminates; let
\[
  R=\Q[a_d^{\pm1},a_0,\dots,a_{d-1},\hbar] .
\]
Applying $\tau$ to $[\widetilde P,\widetilde Q]=\hbar$
gives $[\widetilde P,\tau(\widetilde Q)]=\hbar$, so $Y=\tau(\widetilde Q)-\widetilde Q$ commutes
with $\widetilde P$ and, by Proposition~\ref{prop:unique} (over the field of fractions of $R$,
with $z/\hbar$ and $g/\hbar$ in place of $z$ and $g$), $Y=\sum_jf_j\widetilde P^{\,j}$ with scalars $f_j$. The coefficients of
$Y$ lie in $\hbar R[z,z^{-1}]$, because $\tau$ is the identity modulo $\hbar$, and the leading
coefficient of $\widetilde P^{\,j}$ is $(a_dz^{-1})^{2j}$; by descending induction on $j$,
$f_j\in\hbar R$. Now give weights $2d-1$, $2$, $2d+1$, $2(d-k)$ to $z$, $\partial$, $\hbar$, $a_k$.
The relations are homogeneous, $\alpha$ and $\tau$ preserve weights, $W$ has weight $1$, $P$ weight
$2$ and $Q$ weight $2d-1$. Hence $f_j$ is homogeneous of weight $2d-1-2j$. But all generators of
$R$ have weight $\ge0$, so a nonzero homogeneous element of $\hbar R$ has weight $\ge2d+1$. Thus
$Y=0$.
\end{proof}

\section{Endomorphisms of the second Weyl algebra}\label{sec:weyl2}

In this section the pairs of Theorem~\ref{thm:z} are used to construct endomorphisms of the second
Weyl algebra $A_2=K\langle x_1,x_2,\partial_1,\partial_2\rangle$ that are not automorphisms. The
first such endomorphism was given by Kiselev \cite{KiselevA2} (see also Petkov \cite{Petkov}); in
our notation his construction rests on the pair for $g=s(s+1)/\sqrt3$ (Remark~\ref{rem:kiselev}).
The construction is stated for a class of pairs (Definition~\ref{def:rsp},
Theorem~\ref{thm:weyl2}); the pairs of Theorem~\ref{thm:z} with $g(0)=0$, in their form with $\hbar$, belong to it.
Propositions \ref{prop:core2} and \ref{prop:deform} are formalized; Theorem~\ref{thm:weyl2} is
not, and was checked by exact computation in the examples of Section~\ref{sec:weyl2ex}.

\subsection{Deformations of $g$ are inner}
We return to the setting of Section~\ref{sec:setting}. For a second polynomial $\gamma\in K[s]$ put
\[
  W_\gamma=c\,\gamma(D),\qquad
  \Gamma_\gamma=\sum_{k=0}^{\deg\gamma}\frac{2}{2k+1}\;\ad^k(W)\;\gamma^{[k]}(P).
\]
The element $WW_\gamma+W_\gamma W$ is the derivative of $P$ in the direction $\gamma$, that is, the
coefficient of $\epsilon$ in $P$ computed for $g+\epsilon\gamma$.

\begin{proposition}\label{prop:core2}
In the notation of Section~\ref{sec:proof} let $\gamma_0=\phi(\gamma(\lambda+u))$,
$\gamma_1=\phi(\partial_u\gamma(\lambda+u))$, and $e_i=\phi(\partial_u^iE)$ for
$E(u)=\sum_k\frac{2}{2k+1}\gamma^{[k]}(\lambda)u^k$. Then $e_0=2\gamma_0-2Ue_1$,
$2Ue_2=2\gamma_1-3e_1$, and
\[
  T\,(e_0\mathcal W)+2(\mathcal W\,c\gamma_0+c\gamma_0\,\mathcal W)=Y'\,T,\qquad
  Y'=e_0\mathcal W+\mathcal Wc\,e_1+c\,e_1\mathcal W .
\]
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{prop:core} applies word for word with $(h_0,h_1,h_2)$ replaced by
$(e_0,e_1,e_2)$ and with $g_1$, $g_2$ replaced by $\gamma_0$, $\gamma_1$ in the relations
\eqref{eq:AB} and in the term $2(\mathcal W\mathcal W_1+\mathcal W_1\mathcal W)$. The only change is
in Step~4, where $g_0cg_1-g_1cg_0=(g_0cg_2-g_1cg_1)c$ becomes
$g_0c\gamma_0-\gamma_0cg_0=(g_0c\gamma_1-\gamma_0cg_1)c$; the final expression is
$S=e_1(c^2g_0-cg_0c-c^2g_1c)+2g_0(ce_1c+c^2e_2c-c^2e_1)=0$.
Proposition~\ref{prop:core} is the case $\gamma=g'$.
\end{proof}

\begin{proposition}\label{prop:deform}
For all $g,\gamma\in K[s]$: $\;[\Gamma_\gamma,P]=WW_\gamma+W_\gamma W$.
\end{proposition}
\begin{proof}
Evaluate Proposition~\ref{prop:core2} at $1\in A$ as in Section~\ref{sec:proof}: $T(1)=0$,
$(e_0\mathcal W)(1)=\Gamma_\gamma$ and $T(x)=2(Px-xP)$.
\end{proof}

Now let $A_\hbar$, $\alpha$, $\tau$, $\widetilde P$, $\widetilde Q$ be as in
Section~\ref{sec:spectral}, and let $\varepsilon$ be the derivation of $A_\hbar[\hbar^{-1}]$ with
$\varepsilon(\hbar)=\hbar$, $\varepsilon(\partial)=\partial$, $\varepsilon(z)=0$. It commutes with
$\alpha$. Put
\[
  \gamma=s\,g'-\tfrac12g,\qquad
  \widetilde\Gamma=\sum_{k=0}^{d}\frac{2}{2k+1}\,\ad^k(\widetilde W)\,\gamma^{[k]}(\widetilde P),
  \qquad \ad(x)=\bigl(\partial-\tfrac{\hbar}{2z}\bigr)x-x\widetilde P .
\]
\begin{corollary}\label{cor:euler}
$\varepsilon(\widetilde P)=\widetilde P+\hbar^{-1}[\widetilde\Gamma,\widetilde P]$ and
$\varepsilon(\widetilde Q)=\hbar^{-1}[\widetilde\Gamma,\widetilde Q]$.
\end{corollary}
\begin{proof}
It is enough to prove the statements for $P$, $Q$ and $\Gamma=\alpha^{-1}(\widetilde\Gamma)$.
Since $\varepsilon(W)=z^{-1}\partial g'(\partial)=W_\gamma+\frac12W$, we get
$\varepsilon(P)=P+WW_\gamma+W_\gamma W$. With $D=\partial$ and $z/\hbar$, $g/\hbar$, $\gamma/\hbar$ in
place of $z$, $g$, $\gamma$ the relations \eqref{eq:rel} hold, $P$ is the operator of
Theorem~\ref{thm:main}, and Proposition~\ref{prop:deform} reads
$[\Gamma,P]=\hbar(WW_\gamma+W_\gamma W)$. This is the first statement. Applying $\varepsilon$ to
$[P,Q]=\hbar$ and using the Jacobi identity, $Y=\varepsilon(Q)-\hbar^{-1}[\Gamma,Q]$ commutes with
$P$. As in the proof of Lemma~\ref{prop:even} (generic coefficients, the same
weights; $\varepsilon$ preserves weights and $\Gamma$ has the weight $2d+1$ of $\hbar$),
$Y=\sum_jf_jP^j$ with $f_j\in R$ homogeneous of the odd weight $2d-1-2j$. All generators of $R$
except $\hbar$ have even weight, so $f_j$ is divisible by $\hbar$; as all weights are nonnegative
and $\hbar$ has weight $2d+1>2d-1-2j$, this gives $f_j=0$.
\end{proof}

\subsection{Regular symmetric pairs}
The construction below uses only a few properties of the pair, which we isolate. Let
$\mathcal O\subset A_\hbar$ be the $K[\hbar]$-subalgebra generated by
\[
  z,\qquad u=\hbar z^{-1},\qquad y=z^{-1}\bigl(\partial-\tfrac{\hbar}{2z}\bigr);
\]
then $[y,z]=u$, the anti-automorphism $\tau$ fixes $z$ and $y$, and $\varepsilon(z)=0$,
$\varepsilon(y)=y$, $\varepsilon(u)=u$. Reduction modulo $\hbar$ in $A_\hbar$ maps $\mathcal O$ onto
the polynomial ring $K[z,y]\subset K[z,z^{-1},\xi]$, $y=\xi/z$; we write $\widehat X\in K[z,y]$ for
the image of $X\in\mathcal O$.

\begin{definition}\label{def:rsp}
A \emph{regular symmetric pair} is a triple $(P,Q,\Gamma)$ of elements of $\mathcal O$ such that
\begin{enumerate}
\item[(a)] $[P,Q]=\hbar$;
\item[(b)] $\tau(P)=P$ and $\tau(Q)=Q$;
\item[(c)] $\varepsilon(P)=P+\hbar^{-1}[\Gamma,P]$ and $\varepsilon(Q)=\hbar^{-1}[\Gamma,Q]$;
\item[(d)] for every field $L\supseteq K(\hbar)$, the elements of $A_\hbar\otimes_{K[\hbar]}L$
commuting with $P$ and $Q$ are the scalars $L$.
\end{enumerate}
\end{definition}
Since $[P,Q]=\hbar$, the functions $\widehat P,\widehat Q$ satisfy
$\{\widehat P,\widehat Q\}=1$ for the bracket of Section~\ref{sec:classical}; in the coordinates
$(z,y)$ this means that the Jacobian determinant of $(\widehat P,\widehat Q)$ is $\pm z$, so the line
$z=0$ is a fold of the map $(\widehat P,\widehat Q)\colon\mathbb A^2\to\mathbb A^2$. Condition (c)
says that the dependence of the pair on $\hbar$ is, up to the scaling of $P$, given by an inner
derivation.

\begin{proposition}\label{prop:airyrsp}
Let $g\in K[s]$ have degree $d\ge1$ and $g(0)=0$. Then
$(\widetilde P,\widetilde Q,\widetilde\Gamma)$ is a regular symmetric pair. Its classical limit is
the pair $(p,q)$ of Section~\ref{sec:classical}, with $w=g(zy)/z\in K[z,y]$, and
$\widehat{\widetilde\Gamma}=2\int_0^w\gamma(p-x^2)\,dx$.
\end{proposition}
\begin{proof}
$\widetilde W=z^{-1}g(zy)$ lies in $\mathcal O$ because $g(0)=0$; then
$\widetilde P=\widetilde W^2+zy+\frac12u$, and $\widetilde Q$, $\widetilde\Gamma$ are polynomials in
$zy$, $\widetilde W$, $\widetilde P$ and $z$. (a) is Theorem~\ref{thm:main}, (b) is Lemma~\ref{prop:even}, (c) is Corollary~\ref{cor:euler}, and (d) follows from
Proposition~\ref{prop:unique} applied over $L$ (with $z/\hbar$ and $g/\hbar$ in place of $z$ and
$g$, as in the proof of Corollary~\ref{cor:euler}): an element commuting
with $P$ is a polynomial $f(P)$, and $[f(P),Q]=\hbar f'(P)$. Modulo $\hbar$ the operation $\ad$
becomes multiplication by $\xi-p=-w^2$, which gives the last formula.
\end{proof}

\subsection{The lifting theorem}
Fix $z_0\in K^\times$ and put, in $A_2$,
\[
  Z=z_0+x_1x_2,\qquad f=x_1Z,\qquad
  V=x_1^2\partial_1-(z_0+2x_1x_2)\partial_2,\qquad
  \sigma=\frac{1}{z_0}\Bigl(1-\frac{2x_1x_2}{z_0}\Bigr)\partial_1+\frac{4x_2^2}{z_0^2}\,\partial_2 .
\]
Then $[V,f]=0$, $[V,Z]=-f$, $[V,x_1]=x_1^2$, $[\sigma,f]=1$ and $[\sigma,V]=-6z_0^{-2}x_2V$. Let
$C=K[x_1,x_2]\langle V\rangle\subset A_2$; it is a free left $K[x_1,x_2]$-module on the powers of $V$,
$f$ is central in $C$, and $C[f^{-1}]=K[f^{\pm1},Z^{\pm1}]\langle V\rangle$ because $x_1=f/Z$ and
$x_2=Z(Z-z_0)/f$.

Let $\vartheta\in K[Z]$ with $\vartheta(0)=0$, write $\vartheta=Z\vartheta_1$, and let
$\lambda_0\in K^\times$. Put $\hbar=f^3/\lambda_0$ and
$\widehat\xi=\vartheta(Z)-\lambda_0^{-1}f^2V$, so that $[\widehat\xi,Z]=\hbar$. The assignment
$z\mapsto Z$, $\partial\mapsto\widehat\xi$, $\hbar\mapsto f^3/\lambda_0$ defines a homomorphism
$\rho\colon A_\hbar\to C[f^{-1}]$, and
\[
  \rho(u)=\lambda_0^{-1}f^2x_1,\qquad
  \rho(y)=\xi_1:=\vartheta_1(Z)-\lambda_0^{-1}fx_1V-(2\lambda_0)^{-1}fx_1^2 ,
\]
so $\rho(\mathcal O)\subset C$. For a regular symmetric pair we denote $\rho(P)$, $\rho(Q)$,
$\rho(\Gamma)$ again by $P$, $Q$, $\Gamma$; they are elements of $C$ with $[P,Q]=f^3/\lambda_0$.

\begin{theorem}[Lifting]\label{thm:weyl2}
Let $(P,Q,\Gamma)$ be a regular symmetric pair, and let $z_0,\lambda_0,\vartheta$ be as above. Let
$p_0,q_0,k_1\in K$, $s_1=\vartheta_1(0)$,
\[
  F_0(Z)=(\widehat P-k_1\widehat Q)(Z,\vartheta_1(Z))-p_0+k_1q_0,\qquad
  G_0(Z)=\widehat Q(Z,\vartheta_1(Z))-q_0 .
\]
Assume
\begin{enumerate}
\item[(i)] $G_0(0)=G_0(z_0)=0$ and $F_0(0)=F_0(z_0)=0$ (the points $Z=0$ and $Z=z_0$ of the curve
$y=\vartheta_1(z)$ have the same image $(p_0,q_0)$);
\item[(ii)] $(\widehat P_y-k_1\widehat Q_y)(0,s_1)=0$ and $F_0'(0)=F_0'(z_0)=0$;
\item[(iii)] $\displaystyle\int_0^{z_0}\vartheta(Z)\,dZ
=\widehat\Gamma(0,s_1)-\widehat\Gamma(z_0,\vartheta_1(z_0))$.
\end{enumerate}
Then
\[
  a=\frac{P-p_0-k_1(Q-q_0)}{f^2},\qquad b=\frac{Q-q_0}{f}
\]
lie in $C$, and there is $n(f)=n_0+n_3f^3$ with $n_0,n_3\in K$ such that, with
$A'=f^2a$, $B'=fb$, $\Theta=\int_0^Z\vartheta$ and $\zeta=Z(Z-z_0)(2Z-z_0)/z_0^2$,
\[
  N=-3\,\Gamma-3\,\Theta(Z)+\tfrac12(A'B'+B'A')+3p_0B'+\tfrac32k_1B'^2+\lambda_0^{-1}\zeta(Z)f^2V,
  \qquad \widehat D=\sigma+\lambda_0\,\frac{N+n(f)}{f^4}
\]
satisfy $\widehat D\in A_2$. The assignment
\[
  x_1\mapsto f,\qquad \partial_1\mapsto\widehat D,\qquad \partial_2\mapsto a,\qquad
  x_2\mapsto\lambda_0\,b
\]
defines an injective endomorphism of $A_2$ which is not surjective.
\end{theorem}

If $\widehat Q_y(0,s_1)\ne0$, the equation $F_0'(0)=0$ in (ii) follows from the first equation of
(ii), because the Jacobian matrix of $(\widehat P,\widehat Q)$ has rank one on the fold $z=0$; then
$k_1$ is the slope $dp/dq$ of the image of the fold at $(p_0,q_0)$. Condition (iii) is linear in
$\vartheta$, and replacing $\vartheta$ by $\vartheta+tZ^2(Z-z_0)^2$ does not affect (i) and (ii) and
adds $tz_0^5/30$ to the left side of (iii). So (iii) can always be achieved once (i) and (ii) hold.
For the pairs of Proposition~\ref{prop:airyrsp} with $g'(0)=1$, condition (iii) reads
$\int_0^{z_0}\vartheta\,dZ=2\int_v^{s_1}\gamma(p_0-x^2)\,dx$ with $v=g(\vartheta(z_0))/z_0$.

\begin{proof}
\emph{Step 1: $a,b\in C$.} Modulo the two-sided ideal $f^2C$ the elements $Z$ and $\xi_1$ commute
($[\xi_1,Z]=\rho(u)\in f^2C$), and $E:=\vartheta_1(Z)-\xi_1$ satisfies $E^2\equiv0$, $ZE\equiv0$.
As $P$ and $Q$ are noncommutative polynomials in $Z$, $\xi_1$ and $\rho(u)$,
\[
  P\equiv\widehat P(Z,\vartheta_1(Z))-\widehat P_y(0,s_1)E,\qquad
  Q\equiv\widehat Q(Z,\vartheta_1(Z))-\widehat Q_y(0,s_1)E \pmod{f^2C}.
\]
A polynomial in $Z$ is divisible by $f^k$ in $K[x_1,x_2]$ if and only if it vanishes to order $k$
at $Z=0$ and at $Z=z_0$, and the coefficient $-\lambda_0^{-1}fx_1$ of $V$ in $-E$ is not divisible
by $f^2$. Hence $b\in C$ is equivalent to $G_0(0)=G_0(z_0)=0$, and $a\in C$ to (ii) together with
$F_0(0)=F_0(z_0)=0$.

\emph{Step 2: the commutators with $a$ and $b$.} Let $\pi=-f^{-1}V$, so that $[\pi,Z]=1$ and
$\widehat\xi=\vartheta(Z)+\hbar\pi$. Let $D_0$ be the derivation of $C[f^{-1}]$ with $D_0(f)=f$,
$D_0(Z)=0$, $D_0(V)=V$. Comparing on the generators $f$, $Z$, $V$,
\[
  f\,[\sigma,\,\cdot\,]=D_0+[\zeta(Z)\pi,\,\cdot\,]\qquad\text{on }C[f^{-1}].
\]
Moreover $D_0(\hbar)=3\hbar$ and $D_0(\widehat\xi)=3(\widehat\xi-\vartheta(Z))$, so
$D_0\circ\rho=\rho\circ3\varepsilon+3\hbar^{-1}[\Theta(Z),\rho(\,\cdot\,)]$ on $A_\hbar$. By (c),
\[
  D_0(P)=3P+3\hbar^{-1}[\Gamma+\Theta,P],\qquad D_0(Q)=3\hbar^{-1}[\Gamma+\Theta,Q].
\]
Write $N=-3(\Gamma+\Theta)+N_1+\lambda_0^{-1}\zeta f^2V$. From $[A',B']=\hbar$ one gets
$[N_1,B']=\hbar B'$ and $[N_1,A']=-\hbar(A'+3p_0+3k_1B')$, and with $D_0(a)=f^{-2}D_0(A')-2a$,
$D_0(b)=f^{-1}D_0(B')-b$ this gives
$\lambda_0[N,a]+f^4[\sigma,a]=0$ and $\lambda_0[N,b]+f^4[\sigma,b]=0$. Hence, for every
$n(f)\in K[f]$, the element $\widehat D$ commutes with $a$ and $b$, and $[\widehat D,f]=1$,
$[a,\lambda_0b]=1$, $[a,f]=[b,f]=0$. It remains to choose $n$ with $N+n(f)\in f^4C$.

\emph{Step 3: gradings.} Introduce a central variable $\hbar_0$ and the algebra $\mathbb A$ over
$K[\hbar_0]$ generated by $x_i,\partial_i$ with $[\partial_i,x_i]=\hbar_0$; it is graded with
weights $1,-1,-4,-2,-3$ for $x_1,x_2,\partial_1,\partial_2,\hbar_0$. All of the above lifts to
$\mathbb A$, in the following form: $[V,Z]=-\hbar_0f$, $[\pi,Z]=\hbar_0$,
$\hbar=f^3\hbar_0/\lambda_0$, $[\sigma,f]=\hbar_0$, $[\sigma,V]=-6\hbar_0z_0^{-2}x_2V$,
$\rho(y)=\vartheta_1(Z)-\lambda_0^{-1}fx_1V-(2\lambda_0)^{-1}\hbar_0fx_1^2$,
$f[\sigma,\,\cdot\,]=\hbar_0D_0+[\zeta(Z)\pi,\,\cdot\,]$ with $D_0(\hbar_0)=0$, and
$[a,b]=\hbar_0/\lambda_0$; the identities $\lambda_0[N,a]+f^4[\sigma,a]=0$ and
$\lambda_0[N,b]+f^4[\sigma,b]=0$ hold with the same $N$.
The elements $f$, $Z$, $V$, $\sigma$ are homogeneous of weights $1,0,-2,-4$, the image of $\rho$ has
weight $0$, and $C_h=K[\hbar_0][x_1,x_2]\langle V\rangle$. The element $\sigma$ normalizes $C_h$:
$[\sigma,x_1]=\hbar_0z_0^{-1}(1-2x_1x_2/z_0)$, $[\sigma,x_2]=4\hbar_0x_2^2/z_0^2$ and
$[\sigma,V]$ lie in $C_h$, so $[\sigma,C_h]\subset C_h$. Since $x_1$ and $Z$ are
comaximal, $C_h/fC_h=R_1\times R_2$ with $R_1=C_h/x_1C_h$ and $R_2=C_h/ZC_h$. Both are free over
$K[\hbar_0]$, and $R_i/\hbar_0R_i$ is the coordinate ring of a smooth connected symplectic
surface ($K[x_2,V]$ with $\{V,x_2\}=-z_0$, and $K[x_1^{\pm1},V]$ with $\{V,x_1\}=x_1^2$).

\emph{Lemma.} If $M\in C_h$ and $[M,a],[M,b]\in fC_h$, then the image of $M$ in $R_1\times R_2$ lies
in $K[\hbar_0]\times K[\hbar_0]$. Indeed, in $R_i$ the image $\overline M$ commutes with
$\overline a$ and $\overline b$. Modulo $\hbar_0$ this says that $\overline M$ Poisson-commutes with
two functions whose bracket is the nonzero constant $\lambda_0^{-1}$, so $\overline M$ is constant
modulo $\hbar_0$: $\overline M=\kappa+\hbar_0M'$, and $M'$ again commutes with $\overline a$,
$\overline b$. Induction on the degree in $\hbar_0$ proves the lemma.

\emph{Step 4: divisibility.} Suppose $N+n=f^kM_k$ with $M_k\in C_h$ of weight $-k$, $0\le k\le3$,
and $n\in K[\hbar_0,f]$ of weight $0$. Then $[M_k,a]=-\lambda_0^{-1}f^{4-k}[\sigma,a]\in fC_h$ (because $[\sigma,a]\in C_h$ by Step~3), and
likewise for $b$; by the lemma and homogeneity, $\overline{M_k}=(\mu_1,\mu_2)\hbar_0^{k/3}$ with
$\mu_i\in K$ if $3\mid k$, and $\overline{M_k}=0$ otherwise. For $k=0$, Step~1 gives
$N\equiv N_{\rm cl}(Z)$ modulo $fC_h$ for a polynomial $N_{\rm cl}$, so $\mu_1=N_{\rm cl}(z_0)$ and
$\mu_2=N_{\rm cl}(0)$. At both points $A'$ and $B'$ vanish, hence
$\mu_2-\mu_1=3\Theta(z_0)-3\widehat\Gamma(0,s_1)+3\widehat\Gamma(z_0,\vartheta_1(z_0))$,
which is zero by (iii). With $n_0=-\mu_1$ we get $N+n_0\in fC_h$, then $N+n_0\in f^3C_h$ (cases
$k=1,2$), say $N+n_0=f^3M_3$ with $\overline{M_3}=(\mu_1',\mu_2')\hbar_0$.

To prove $\mu_1'=\mu_2'$ let $\dagger$ be the anti-automorphism of $\mathbb A$ fixing $x_i$,
$\partial_i$ and sending $\hbar_0$ to $-\hbar_0$. It fixes $f$, $Z$ and $V$ (the vector field $V$ is
divergence free), hence $\widehat\xi$, and $\dagger\circ\rho=\rho\circ\tau$. By (b),
$P^\dagger=P$ and $Q^\dagger=Q$, so
$a^\dagger=a$, $b^\dagger=b$. Let $D'=\sigma+\lambda_0f^{-1}M_3$. Then $D'$ and $D'^\dagger$ both
commute with $a$, $b$ and have commutator $\hbar_0$ with $f$, so $\Delta=D'^\dagger-D'$ commutes
with $f$, $a$, $b$, hence with $P$ and $Q$. Let $L=K(\hbar_0,f)$; it
contains $K(\hbar)$, since $\hbar=f^3\hbar_0/\lambda_0$ is transcendental over $K$. The homomorphism
$\rho$ extends to an isomorphism of $A_\hbar\otimes_{K[\hbar]}L=L[z^{\pm1}]\langle\partial\rangle$ onto
$C_h\otimes_{K[\hbar_0,f]}L=L[Z^{\pm1}]\langle V\rangle$, the inverse being given by
$V=\lambda_0f^{-2}(\vartheta(Z)-\widehat\xi)$, and $\Delta$ lies in the latter algebra. By (d),
$\Delta\in K(\hbar_0,f)$. Now
$f\Delta=6\hbar_0z_0^{-2}x_2f+\lambda_0(M_3^\dagger-M_3)$ lies in $C_h\cap K(\hbar_0,f)=K[\hbar_0,f]$
(as $C_h$ is free over $K[\hbar_0,x_1,x_2]$ on the powers of $V$, this reduces to
$K[\hbar_0,x_1,x_2]\cap K(\hbar_0,f)=K[\hbar_0,f]$, which holds because a reduced fraction $p/q$ of
elements of $K[\hbar_0,f]$ that is a polynomial in $\hbar_0,x_1,x_2$ has $q$ dividing both a
polynomial in $\hbar_0$ and a polynomial in $f$, by taking resultants)
and is homogeneous of weight $-3$, so $f\Delta\equiv\nu\hbar_0$ modulo $f$ with one $\nu\in K$, the
same in $R_1$ and $R_2$. On the other hand its image is $-2\lambda_0(\mu_1',\mu_2')\hbar_0$. Thus
$\mu_1'=\mu_2'$, and $n=n_0-\mu_1'\hbar_0f^3$ gives $N+n\in f^4C_h$. Setting $\hbar_0=1$ proves
$\widehat D\in A_2$.

\emph{Step 5.} The six relations of $A_2$ hold by Step~2, and $A_2$ is simple, so the endomorphism
is injective. If it were an automorphism, the centralizer $C(f)$ of $f$ would be the image of
$C(x_1)=K[x_1,x_2]\langle\partial_2\rangle$, and $C(f)/fC(f)$ would be a domain. But $x_1,Z\in C(f)$,
$x_1Z=f$, and neither $x_1$ nor $Z$ lies in $fC(f)$, because $Z$ and $x_1$ are not units of $A_2$.
\end{proof}

\subsection{Existence over $K$ and the orders}\label{sec:weyl2ex}
We apply Theorem~\ref{thm:weyl2} to the pairs of Proposition~\ref{prop:airyrsp}, for $g$ of degree
$d\ge2$ with $g(0)=0$, $g'(0)=1$. In the coordinates $(z,y)$ the fold $z=0$ is mapped by
$y\mapsto(y^2,\,2\int_0^yg'(y^2-x^2)\,dx)$.
Take $s_1=0$, that is $\vartheta=O(Z^2)$. Then $p_0=q_0=k_1=0$, the equations of (ii) at $Z=0$ hold,
and $a=P/f^2$, $b=Q/f$. With $v\in K^\times$, $\xi_0=-v^2$ and $z_0=g(\xi_0)/v$, condition (i) is the
single equation $g(-v^2)/v+2\int_0^vg'(-x^2)\,dx=0$, which for $g=s+\sum_{i=2}^dc_is^i$ reads
\[
  \sum_{i=2}^{d}\frac{(-1)^i}{2i-1}\,c_i\,v^{2i-2}=1 .
\]
It is linear in the coefficients of $g$. So for every $d\ge2$ and every $v\in K^\times$ there are
polynomials $g$ of degree $d$ over $K$ satisfying it; if moreover $z_0\ne0$ and
$\partial_\xi p(z_0,\xi_0)\ne0$, a polynomial $\vartheta$ of degree at most $4$ satisfying (i)--(iii) is
obtained by solving linear equations (the three conditions on $\vartheta(z_0)$, $\vartheta'(z_0)$
and $\int_0^{z_0}\vartheta$ are independent on $Z^2K[Z]_{\le2}$: the determinant of the three
functionals on the basis $Z^2,Z^3,Z^4$ is $z_0^{9}/30$).

\begin{proposition}[Orders]\label{prop:orders2}
Let $g$ have degree $d\ge2$, $g(0)=0$, and leading coefficient $a_d$, and suppose that the hypotheses of
Theorem~\ref{thm:weyl2} hold for the pair of Proposition~\ref{prop:airyrsp} with $p_0=q_0=k_1=0$.
Then the orders of $f$, $a$, $\lambda_0b$, $\widehat D$ as differential operators (elements of
$A_2$ filtered by the degree in $\partial_1,\partial_2$) are
\[
  0,\qquad 2d,\qquad d(2d-1),\qquad d(2d+1).
\]
\end{proposition}
\begin{proof}
For $X=\sum_{j\le m}c_jV^j\in C[f^{-1}]$ with $c_m\ne0$ call $m$ the $V$-degree and $c_m$ the
leading coefficient of $X$. Since $V$ acts on the coefficients by a derivation, leading
coefficients are multiplicative; and since the symbol of $V$ is a non-zero linear form in the
symbols of $\partial_1,\partial_2$, an element of $C$ of $V$-degree $m$ has order $m$ in $A_2$.
In the same way, in $A_\hbar$ the coefficient of the highest power of $\partial$ is multiplicative,
and $\rho$ maps an element of order $m$ with leading coefficient $c(z,\hbar)$ to an element of
$V$-degree $m$ with leading coefficient $c(Z,f^3/\lambda_0)(-f^2/\lambda_0)^m\ne0$. So it is enough to
compute orders and leading coefficients in $A_\hbar$. Let
$\beta_m=\int_0^1(1-t^2)^m\,dt=\sum_k(-1)^k\binom mk\frac1{2k+1}$; then $\beta_d=\frac{2d}{2d+1}\beta_{d-1}$.

The element $zy=\partial-\frac\hbar{2z}$ has order $1$ and leading coefficient $1$, so
$\widetilde W$ has order $d$ and leading coefficient $a_dz^{-1}$, and $\widetilde P$ has order $2d$
and leading coefficient $a_d^2z^{-2}$. In $\widetilde Q=z+\sum_jh_j(zy)\widetilde W\widetilde P^{\,j}$
the term with index $j$ has order at most $d-1-j+d+2dj$; the highest is $j=d-1$, where
$h_{d-1}=2d\,a_d\beta_{d-1}$. So $\widetilde Q$ has order $d(2d-1)$ and leading coefficient
$2d\beta_{d-1}a_d^{2d}z^{1-2d}$. For $x$ of order $m$ with leading coefficient $c$, the element
$\ad(x)$ has order $m+2d$ and leading coefficient $-a_d^2z^{-2}c$. Hence every term
$\ad^k(\widetilde W)\gamma^{[k]}(\widetilde P)$ of $\widetilde\Gamma$ has order $d+2dk+2d(d-k)=d(2d+1)$,
with leading coefficient $(-1)^k\binom dk(d-\frac12)\,a_d^{2d+2}z^{-2d-1}$, because $\gamma=sg'-\frac12g$
has leading coefficient $(d-\frac12)a_d$. Summing with the weights $\frac2{2k+1}$, the coefficient of
$\partial^{d(2d+1)}$ in $\widetilde\Gamma$ is $(2d-1)\beta_d\,a_d^{2d+2}z^{-2d-1}$. The coefficient of
$\partial^{d(2d+1)}$ in $\frac12(\widetilde P\widetilde Q+\widetilde Q\widetilde P)$ is
$2d\beta_{d-1}a_d^{2d+2}z^{-2d-1}$. Therefore the coefficient of $\partial^{d(2d+1)}$ in
$-3\widetilde\Gamma+\frac12(\widetilde P\widetilde Q+\widetilde Q\widetilde P)$ is
\[
  \bigl(2d\beta_{d-1}-3(2d-1)\beta_d\bigr)a_d^{2d+2}z^{-2d-1}
  =-\frac{8d(d-1)}{2d+1}\,\beta_{d-1}\,a_d^{2d+2}z^{-2d-1},
\]
which is not zero for $d\ge2$. The remaining terms $-3\Theta(Z)$, $\lambda_0^{-1}\zeta(Z)f^2V$ and
$n(f)$ of $N+n(f)$ have $V$-degree at most $1$, and $\sigma$ has order $1$. As $a=P/f^2$, $b=Q/f$
and $\widehat D=\sigma+\lambda_0(N+n(f))/f^4$, the claim follows.
\end{proof}

For $d=1$ the last coefficient vanishes, in accordance with the fact that the pair for $g=s$ is
the standard fold up to a linear change of coordinates.

\begin{theorem}\label{thm:family}
Let $d\ge2$, $g_d=s+(-1)^d(2d-1)\,s^d$, $z_0=2d-2$ and $\lambda_0=1$. There is a polynomial
$\vartheta\in Z^2\Q[Z]$ of degree at most $4$ such that the hypotheses of Theorem~\ref{thm:weyl2}
hold for the pair of Proposition~\ref{prop:airyrsp} attached to $g_d$, with $p_0=q_0=k_1=0$.
Consequently, for every $d\ge2$ there is an injective, non-surjective endomorphism of $A_2(\Q)$
under which $x_1$, $\partial_2$, $x_2$, $\partial_1$ are sent to differential operators of orders
\[
  0,\qquad 2d,\qquad d(2d-1),\qquad d(2d+1).
\]
\end{theorem}
\begin{proof}
Take $v=1$, $\xi_0=-1$. Then $g_d(-1)=2d-2=z_0v\ne0$, and the equation displayed above holds:
$\frac{(-1)^d}{2d-1}c_d=1$. In the coordinates $(z,\xi)$, $\xi=zy$, the classical pair is
$p=\xi+g(\xi)^2/z^2$, $q=z+2\int_0^{w}g'(p-x^2)\,dx$ with $w=g(\xi)/z$, so
$(p,q)(z_0,\xi_0)=(0,0)$, and
\[
  \partial_\xi p(z_0,\xi_0)=1+\frac{2g_d(-1)g_d'(-1)}{z_0^2}=1+\frac{2\bigl(1-d(2d-1)\bigr)}{2d-2}=-2d\ne0 .
\]
With $s_1=0$ the conditions at $Z=0$ hold because $p$, $q$, $\partial_yp$ and $\partial_zp$ vanish at
$(z,y)=(0,0)$. The conditions at $Z=z_0$ are $\vartheta(z_0)=\xi_0$ and
$\vartheta'(z_0)=-\partial_zp/\partial_\xi p$ at $(z_0,\xi_0)$; together with (iii) these are three
independent linear conditions on $\vartheta\in Z^2\Q[Z]_{\le2}$, as noted above. The orders are given
by Proposition~\ref{prop:orders2}.
\end{proof}

Theorem~\ref{thm:family} rests on Theorem~\ref{thm:weyl2}, whose proof is a written proof. For
$d=2$, $3$ and $4$ the endomorphisms of Theorem~\ref{thm:family} were also verified directly
($g_2=s+3s^2$, $g_3=s-5s^3$ and $g_4=s+7s^4$ are lines of the table below).

\begin{corollary}\label{cor:weyl2}
For $d=2$ and $d=3$ there are polynomials $g$ of degree $d$ and data over $\Q$ satisfying the
hypotheses of Theorem~\ref{thm:weyl2} for the pair of Proposition~\ref{prop:airyrsp}, hence injective, non-surjective endomorphisms of $A_2(\Q)$ in which
$\partial_2$ and $x_2$ are sent to $f^{-2}(P-p_0-k_1(Q-q_0))$ and $\lambda_0f^{-1}(Q-q_0)$ for a
pair $(P,Q)$ of Theorem~\ref{thm:z} of orders $(2d,d(2d-1))$.
\end{corollary}

For the following data the elements $P$, $Q$, $a$, $b$, $N$ and $\widehat D$ were computed with
exact rational arithmetic, and the six relations of $A_2$ were checked directly
(Section~\ref{sec:lean}):
\begin{center}\small
\begin{tabular}{llll}
$d$ & $g$ & $(v,s_1,z_0)$ & $n(f)$\\ \hline
$2$ & $s+3s^2$ & $(1,0,2)$ & $-\frac12f^3$\\
$2$ & $s+\frac35s^2$ & $(2,1,\frac65)$ & $\frac{122}{25}-\frac12f^3$\\
$2$ & $s+\frac4{15}s^2$ & $(3,\frac12,\frac{35}9)$ & $\frac{29}{100}-\frac12f^3$\\
$3$ & $s+s^2+\frac{10}{51}s^3$ & $(2,1,\frac6{17})$ & $\frac{4846}{595}-\frac12f^3$\\
$3$ & $s+s^2+\frac{5}{48}s^3$ & $(2,0,\frac83)$ & $-\frac12f^3$\\
$3$ & $s-5s^3$ & $(1,0,4)$ & $-\frac12f^3$\\
$4$ & $s+7s^4$ & $(1,0,6)$ & $-\frac12f^3$
\end{tabular}
\end{center}
(with $\lambda_0=1$). In the lines with $s_1=0$ the orders are $(0,4,6,10)$ for $d=2$,
$(0,6,15,21)$ for $d=3$ and $(0,8,28,36)$ for $d=4$; in the line of $s+s^2+\frac5{48}s^3$ $\widehat D-\sigma$ has $11631$ terms and total degree $142$ in
$x_1,x_2$. If condition (iii) is dropped, the check $N+n(f)\in f^4C$ fails at the first step and
all others pass, as Step~4 predicts.

\begin{remark}[Relation to Kiselev's endomorphism]\label{rem:kiselev}
In \cite{KiselevA2}, $r=x(2-3xq)$, $y=2-3xq$, $H=r^3\partial_y+b(y)-\frac{r^3}{2y}$,
$Z=y^{-1}(H^2-1)$, $A=Z^2+24(H+\frac{r^3}{2y})$, $B=ZA+12HZ+216y$, and the endomorphism is
$(r,\,B/(5184r),\,D,\,(A-24)/r^2)$. With $\xi=(H-1)/2$ one has $[\xi,y]=r^3/2=:\hbar$ and
\[
  A=48\,P_g+24,\qquad B=216\,Q_g\qquad\text{for } g(s)=s(s+1)/\sqrt3
\]
(the pair of Theorem~\ref{thm:z} for the algebra generated by $y^{\pm1}$ and $\xi$; both sides are
defined over $\Q$). His polynomial $b$ satisfies $b(0)=1$, $b'(0)=0$,
which is the normalization $s_1=0$ above, and its five conditions correspond to (i)--(iii). His operator $D$
is $(5r)^{-1}(E-Z/r^3-4ST+144T/r^2+4)$ with an Euler operator $E$; the term $Z/r^3$ is the case
$d=2$ of $\Gamma/\hbar$. So Theorem~\ref{thm:weyl2} for $d=2$ is a reformulation of his
construction, and the case $d\ge3$ extends it to the other members of the family. In
\cite{KiselevFamilies} the scalar $1$ in $Z=y^{-1}(H^2-1)$ is replaced by a polynomial
$\lambda(r)$, which gives families of endomorphisms, all with the same pair of orders $(4,6)$.
The endomorphisms of Petkov \cite{Petkov} are of a different kind: all four generators are sent to
operators of order $2$, none of the images has order $0$, and the construction is not based on a
pair in one variable. We have not examined whether they are related to the endomorphisms of
Theorem~\ref{thm:family} by automorphisms of $A_2$. Apart from these, we did not find injective,
non-surjective endomorphisms of $A_2$ of orders other than $(0,4,6,10)$ in the literature we
consulted.
\end{remark}

\subsection{The index of the image}
For an injective endomorphism $\varphi$ of $A_2$ the division ring of fractions of $A_2$ is a left
and a right vector space over that of $\varphi(A_2)$; we call the two dimensions the left and the
right index of $\varphi$. They do not change when $\varphi$ is composed on either side with an
automorphism of $A_2$.

\begin{proposition}\label{prop:index}
Let $\varphi$ be an endomorphism of $A_2$ given by Theorem~\ref{thm:weyl2} for the pair of
Proposition~\ref{prop:airyrsp}, with $\deg g=d$. Then the left index and the right index of
$\varphi$ are at least $2d$.
\end{proposition}
\begin{proof}
\emph{Symbols.} For a monomial $x_1^ix_2^j\partial_1^k\partial_2^l$ put $\deg=-i+j+4k+2l$, the
negative of its weight in Step~3 of the proof of Theorem~\ref{thm:weyl2}. For $X\in A_2$, $X\ne0$,
written in such monomials, let $\bar X\in\mathcal P=K[x_1,x_2,y_1,y_2]$ be the sum of its terms of
highest degree, with $y_i$ in place of $\partial_i$. A commutator lowers the degree by $3$, so
$\overline{XY}=\bar X\,\bar Y$. If $\mathbb X\in\mathbb A$ is homogeneous and not divisible by $\hbar_0$,
and $X$ is its image under $\hbar_0\mapsto1$, then $\bar X$ is the image of $\mathbb X$ in
$\mathbb A/\hbar_0\mathbb A=\mathcal P$.

By Steps~3 and~4, $f$, $\widehat D$, $a$, $\lambda_0b$ are images of homogeneous elements of
$\mathbb A$, of the weights of $x_1$, $\partial_1$, $\partial_2$, $x_2$, which satisfy the relations
of these generators with $\hbar_0$ in place of $1$. So $\varphi$ is the specialization at
$\hbar_0=1$ of a homomorphism $\mathbb A\to\mathbb A$ of graded $K[\hbar_0]$-algebras. The images
$f$, $D_c$, $a_c$, $\lambda_0b_c$ in $\mathcal P$ of the four elements therefore satisfy
$\{D_c,f\}=1$, $\{a_c,\lambda_0b_c\}=1$, and the other brackets vanish, for the Poisson bracket
$\{y_i,x_j\}=\delta_{ij}$. In particular they are not zero, that is, the four elements of $\mathbb A$ are not divisible by
$\hbar_0$. The Jacobian determinant of $(f,\lambda_0b_c,D_c,a_c)$ is $\pm1$, so these
four polynomials are algebraically independent, and for $X\ne0$ in $A_2$
\[
  \overline{\varphi(X)}=\bar X(f,\lambda_0b_c,D_c,a_c)\ne0 .
\]
Hence the symbols of the non-zero elements of $B=\varphi(A_2)$ lie in the field
$M'=K(f,a_c,b_c,D_c)$.

\emph{Independent elements.} Let $\nu$ and $\sigma_c$ be the symbols of $V$ and $\sigma$,
$\xi_c=\vartheta_1(Z)-\lambda_0^{-1}fx_1\nu$ the symbol of $\rho(y)$, and $w_c=g(Z\xi_c)/Z$ the symbol
of $\varpi:=\rho(\widetilde W)\in C$. The symbols of $P$ and $Q$ are
\[
  p_c=Z\xi_c+w_c^2,\qquad q_c=Z+2\int_0^{w_c}g'(p_c-x^2)\,dx
\]
(Proposition~\ref{prop:airyrsp}), and $a_c=f^{-2}(p_c-p_0-k_1(q_c-q_0))$, $b_c=f^{-1}(q_c-q_0)$. Let
$L=K(f)$. Then $K(x_1,x_2)=K(f,Z)$ and $L(Z,\nu)=L(Z,\xi_c)=L(p_c,w_c)$, because
$Z\xi_c=p_c-w_c^2$ and $Z=g(p_c-w_c^2)/w_c$; so $p_c$, $w_c$ are algebraically independent over $L$.
Now
\[
  w_c\,q_c=g(p_c-w_c^2)+2w_c\int_0^{w_c}g'(p_c-x^2)\,dx
\]
is a polynomial in $w_c$ of degree $2d$ over $K[p_c]$ (its leading coefficient is
$(-1)^{d+1}a_d/(2d-1)$) with constant term $g(p_c)\ne0$. So $q_c$ is a rational function of degree
$2d$ in $w_c$ over $L(p_c)$, and $[L(p_c,w_c):L(p_c,q_c)]=2d$. Therefore $1,w_c,\dots,w_c^{2d-1}$ are
linearly independent over $L(p_c,q_c)=K(f,a_c,b_c)$. Finally $D_c=\sigma_c+r$ with $r\in K(f,Z,\nu)$,
and $\sigma_c$ is transcendental over $K(f,Z,\nu)$, because $\nu$ and $\sigma_c$ are linear forms in
$y_1,y_2$ with determinant $1$ over $K[x_1,x_2]$. So $D_c$ is transcendental over $K(f,Z,\nu)$, and
$1,w_c,\dots,w_c^{2d-1}$ remain linearly independent over $M'$.

\emph{Conclusion.} Suppose $\sum_{i<2d}\varpi^ie_i=0$ with $e_i$ in the division ring of fractions of
$B$, not all zero. Since $B\cong A_2$ is a Noetherian domain, the $e_i$ have a common right denominator, and
multiplying by it we may assume $e_i\in B$. Let
$n$ be the largest of the degrees of the products $\varpi^ie_i$ with $e_i\ne0$, and $I$ the set of
indices where it is attained. Taking terms of degree $n$ gives
$\sum_{i\in I}w_c^i\,\overline{e_i}=0$ with $\overline{e_i}\in M'$ non-zero, a contradiction. So the
right index is at least $2d$; the same argument with $e_i\varpi^i$ gives the left index.
\end{proof}

By \cite{KiselevA2}, the index of Kiselev's endomorphism is $4$, and the endomorphisms of
\cite{KiselevFamilies} are also of index $4$; we have not verified these two statements. Hence, for $d\ge3$, the endomorphisms of
Theorem~\ref{thm:family} cannot be obtained from these by composing with automorphisms of $A_2$.
We expect that the index is exactly $2d$, but we have not proved the upper bound; in particular we
do not know whether the endomorphisms for two different values $d,d'\ge3$ are equivalent.

\section{Formalization and exact computations}\label{sec:lean}

The Lean~4 development (directory \lean{AiryFamily}, Lean \lean{v4.37.0-rc1} with a pinned
Mathlib) proves:

\begin{quote}
\lean{GenG.main}: let $K$ be a field of characteristic zero, $A$ a $K$-algebra and
$D,z,c\in A$ with $zc=1$, $cz=1$, $Dz=zD+1$. For every $g\in K[X]$, the elements $P$
(\lean{Pop}) and $Q$ (\lean{Qop}) of Theorem~\ref{thm:main} satisfy $PQ-QP=1$.
\end{quote}

The theorem \lean{GenG.Model.pair} instantiates the statement in $A=\End_\Q(\Q(X))$ with $z$ the
multiplication by $X$, $c$ the multiplication by $X^{-1}$ and $D=d/dX$, which shows that the
hypotheses are satisfiable by differential operators. The theorems depend on no axioms beyond the
three standard ones of Lean and Mathlib (\lean{propext}, \lean{Classical.choice},
\lean{Quot.sound}).

\begin{center}\small
\begin{tabular}{lll}
Statement & File & Lean name\\ \hline
Proposition \ref{prop:core} & \lean{GenCore} & \lean{core}\\
$G$, $H$ and \eqref{eq:A} & \lean{GenPoly} & \lean{Hpoly\_eq}, \lean{Hpoly\_eq'}\\
$\phi$, \eqref{eq:der}, Taylor & \lean{GenPhi} & \lean{phi\_deriv}, \lean{phi\_Gpoly}\\
Theorem \ref{thm:main} & \lean{GenMain} & \lean{main}\\
Model in $\End_\Q(\Q(X))$ & \lean{GenModel} & \lean{Model.pair}\\
Proposition \ref{prop:core2} & \lean{GenDeformCore} & \lean{core\_deform}\\
Proposition \ref{prop:deform} & \lean{GenDeform} & \lean{deform}\\
\end{tabular}
\end{center}

Not formalized: the orders and leading coefficients of $P$ and $Q$ (Section~\ref{sec:orders}),
the integral form of $h$ in \eqref{eq:h}, Proposition~\ref{prop:unique}, Lemma~\ref{prop:even},
Corollary~\ref{cor:euler}, Theorems~\ref{thm:weyl2} and~\ref{thm:family}, and
Propositions~\ref{prop:orders2} and~\ref{prop:index}.

\subsection*{Exact computations}
The repository contains the following scripts; all use exact rational arithmetic.
\begin{itemize}
\item \lean{scripts/closed.py}: $[P,Q]=1$, the orders and the leading coefficients of Theorem~\ref{thm:z}
for $17$ polynomials $g$ with $d\le6$.
\item \lean{scripts/dc2/gen.py}: for given $(g,v,s_1)$ it builds $P$, $Q$, $a$, $b$, $N$,
$\widehat D$ and checks $[P,Q]=\hbar$, $a,b\in A_2$, $[a,b]=\lambda_0^{-1}$, the two identities of
Step~2, $N+n(f)\in f^4C$ and $[\widehat D,a]=[\widehat D,b]=0$. It passes for the seven lines of the
table in Section~\ref{sec:weyl2ex}.
\item \lean{scripts/dc2/verify\_A2.py}: an independent implementation of the six relations in
$A_2$; it passes for $g=s+3s^2$, for $g=s+s^2+\frac5{48}s^3$ and for $g_3=s-5s^3$.
\item \lean{scripts/dc2/kis\_compare.py}: the identities of Remark~\ref{rem:kiselev}.
\end{itemize}

\subsection*{Acknowledgements}
The proofs and the Lean formalization were developed with the assistance of Claude (Anthropic).
The mathematical text has not been refereed.

\end{document}